\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newsavebox{\statementbox}
\newenvironment{resultbox}{\par\nopagebreak\addvspace{6pt}\noindent
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.4pt}%
\begin{lrbox}{\statementbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\begin{theorem}}%
{\end{theorem}\end{minipage}\end{lrbox}\fbox{\usebox{\statementbox}}\par\smallskip}
\newtheorem{corollary}{Corollary}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathcal E}

\newcommand{\diag}{\operatorname{diag}}
\allowdisplaybreaks
\title{A Szeg\H{o} law for individual eigenvalues of weighted Hankel moment matrices}
\author{Sultan Zhanakhmetov\\\small Independent researcher, Almaty, Kazakhstan}
\date{December 31, 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare ordered eigenvalues of the moment matrices of $w(t)\dd t$ and $\dd t$ on $[0,1]$. For positive continuous weights the logarithm of their ratio is an explicit average of $\log w$, uniformly from any fixed positive fraction of the spectrum down to the smallest eigenvalue. For smooth weights in the interior, the first correction is half the derivative of a quadratic Fourier functional divided by the matrix size. Its multiplier involves the logarithmic spacing of adjacent Hilbert eigenvalues. We derive that spacing from dilation of polynomials, identify the eigenvalue index by real interpolation of the weight, and treat the lower endpoint by comparing normalized inverse matrices.
\end{abstract}

\section{What does a weight do to one level?}
The determinant of a moment matrix measures the product of all its eigenvalues. Suppose the weight is doubled near just one point of the interval. Which eigenvalues respond most strongly? An asymptotic for the determinant alone cannot answer this question, since increasing the matrix size changes every level. We compare two matrices of the same size at exactly the same index.

Let
\[
 H_N(w)=\left(\int_0^1 t^{i+l}w(t)\dd t\right)_{0\le i,l<N},\quad
 \lambda_1(w)\ge\cdots\ge\lambda_N(w)>0,\qquad
 R_{N,k}(w)=\log\frac{\lambda_k(w)}{\lambda_k(1)} .
\]
Write $w=e^b$. The min--max principle bounds $R_{N,k}$ between the minimum and maximum of $b$. The first result identifies the average between these bounds. The second measures the failure of additivity when two weights are multiplied.

\subsection{The averaging measure}
Put $h=N^{-1}$, $j=N-k$, $s=(k-1/2)h$, $q=1-s=(j+1/2)h$. For $0<M\le1$, let $X$ be the positive root of
\[
 P(X,t)=(1-t)X^2+tX^4=M,\qquad
 X=\left(\frac{2M}{1-t+\sqrt{(1-t)^2+4tM}}\right)^{1/2}.
\]
Use $\dd\sigma=\dd t/(\pi\sqrt{t(1-t)})$ and define $Q_*(M)=\int X\dd\sigma$. This function increases from zero to one. Choose $M=M(s)$ by $Q_*(M)=s$. Put $V=P_x(X,t)$, so that $X_M=1/V$ and
\[
 \dd\mu_q(t)=\frac{\dd\sigma(t)}{V Q_*'(M)},\qquad b_0(s)=\int b\dd\mu_{1-s}.
\]
In particular $\mu_q$ has mass one. The density relative to $\sigma$ is the derivative of $X$ with respect to the level fraction $s$.

\begin{resultbox}\label{leading}
For each fixed positive continuous $w$ on $[0,1]$ and $0<\delta<1$,
\[
 \sup_{\delta N\le k\le N}|R_{N,k}(w)-b_0(s)|\longrightarrow0 .
\]
At the lower endpoint $\dd\mu_0=\sqrt2\,\dd\sigma/(1+t)$. In particular $\lambda_{N-j}(w)/\lambda_N(w)$ divided by the same ratio for $w=1$ tends to one uniformly for $0\le j\le m_N$ whenever $m_N=o(N)$.
\end{resultbox}

\subsection{The first correction}
Write $t(\theta)=(1+\cos\theta)/2$ and use normalized circle averages. At the chosen $s$ put
\[
 p_s=\partial_s X=\frac{1/V}{\av{1/V}},\quad
 \psi_s(\theta)=\int_0^\theta p_s(v)\dd v,\quad
 B(s,\psi_s(\theta))=b(t(\theta)).
\]
Thus $b_d(s)=\av{B(s,\psi)e^{-\ii d\psi}}_\psi$ is real and even in $d$, and its zero mode is the preceding average. Derivatives in $s$ of $B$ keep $\psi$ fixed. Define
\begin{align}
 U&=X(0)p_s(0),\qquad
 Y=\av{X p_s\sin(\psi_s)\cot(\theta/2)}_\theta,\quad
 \tau(s)=\log\frac{U+Y}{U-Y},\label{tau}\\
 \E_s(b)&=\sum_{d\ge1}d\coth(d\tau(s)/2)|b_d(s)|^2.\label{energy}
\end{align}
Here $X(0)$ means the value at angle zero. Section~\ref{gap} proves $0<Y<U$ for $0<s<1$.

\begin{resultbox}\label{strong}
If $b\in C^\infty[0,1]$ is real, uniformly on each compact subinterval of $0<s<1$,
\begin{equation}\label{law}
 R_{N,k}(e^b)=b_0(s)+\frac{C_s(b)}N+O(N^{-2}),\qquad
 C_s(b)=\tfrac12\partial_s\E_s(b).
\end{equation}
The implied constant may depend on the compact interval and on $b$.
\end{resultbox}
In particular $R_{N,k}(w^2)-2R_{N,k}(w)=2C_s(b)/N+O(N^{-2})$. The midpoint in \eqref{law} matters. Replacing it by $k/N$ adds a linear term $-b_0'(k/N)/(2N)$ to the expansion about that point.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{profiles.pdf}
\caption{Weight $1+t$. The leading shift and the coefficient of $1/N$ are computed from the circle integrals alone. The right panel displays the coefficient, before division by $N$.}
\end{figure}

\subsection{Context and proof strategy}
The classical treatment of extremal polynomial norms goes back to Szeg\H{o} \cite{sz}. Widom and Wilf \cite{WW} studied small eigenvalues of large Hankel matrices. Kalyabin \cite{kal} treated Hilbert type matrices, and Zhu, Chen, Emmart and Weems \cite{Z} studied the smallest level for Jacobi weights. Chen and Lawrence \cite{CL} and Chen and Lubinsky \cite{CLu} studied exponential weights on unbounded domains. For the relation between extremal eigenvalues and determinacy of the moment problem see Berg, Chen and Ismail \cite{BCI} and Berg and Szwarc \cite{BS}.

Earlier work on the central spectrum of Hilbert matrices \cite{central} and the full spectrum on analytic Cauchy grids \cite{full} concerns changes in the underlying geometry. Our question concerns the response at matched indices, including indices proportional to $N$. For a smooth weight with no endpoint singularities, Deift, Its and Krasovsky \cite[Theorem 1.20, (1.37)]{DIK} give, after an affine change of interval,
\[
 \sum_{k=1}^N R_{N,k}=N\widehat b_0+\tfrac12\sum_{d>0}d|\widehat b_d|^2+o(1),
\]
where the hats use the original angle $\theta$. The classical strong Szeg\H{o} theorem for Toeplitz determinants uses the full sum without the half \cite{Simon}. In \eqref{energy} both the angle and the spacing vary with the index. With $u=e^{-\tau}$,
\[
 \tfrac12\E_s=\tfrac12\sum_{d>0}d|b_d|^2+\sum_{d>0}\frac{du^d}{1-u^d}|b_d|^2.
\]
The second sum also occurs in Borodin's partition function \cite[Proposition 1.1]{Bor}. For period one set the two normalized power sums equal to $b_d$ and $\overline b_d$, remove the factor $\prod_{d\ge1}(1-u^d)^{-1}$ and take the logarithm. This identifies the scalar expression without assuming positive specializations. Betea and Bouttier \cite{BB} interpret the periodic Schur process in terms of free fermions at finite temperature. In the present formula $\tau$ plays the role of inverse temperature in units of one level step. Its value is fixed by the local Hilbert gap. We make no claim of priority for this multiplier.

The proof starts with a tridiagonal operator that orders the unweighted singular functions. Its oscillatory solutions give a new angle in which a local block of the weight acts by convolution. Dilation fixes the adjacent logarithmic gap. We then solve the limiting equation for a finite change of weight and use the inverse matrix to control the error. Close to the smallest level the oscillatory construction loses uniformity. A separate comparison of inverse moment matrices supplies that endpoint. No asymptotic for a partial product is needed.

\begin{center}\small
\begin{tabular}{ll}\toprule
Symbol & Meaning \\ \midrule
$k,j=N-k$ & descending index from one, distance from the bottom from zero\\
$s,q=1-s$ & midpoint fractions from the top and bottom\\
$M_k,M(s)$ & auxiliary eigenvalue and its limiting quantile\\
$X,V,p_s,\psi_s$ & graph, velocity, density and integrated density\\
$\tau,\E_s,C_s$ & logarithmic gap, quadratic form and correction\\
$\mathcal D,\ \rho_r,\ \mathcal T_\tau$ & dilation, Hilbert ratio and exponential Fourier multiplier\\
\bottomrule\end{tabular}
\end{center}

\section{The common eigenbasis}
Let $A$ send a coefficient vector to its polynomial in $L^2[0,1]$. For orthonormal eigenvectors $v_i$ of $A^*A=H_N(1)$ write $f_i=Av_i/\sqrt{\lambda_i(1)}$. To find the oscillations of $f_i$, put $\mathcal A=-\partial_t t(1-t)\partial_t$ and let $T$ denote multiplication by $t$. Use the operator
\[
 J=h^4\left[N^2\left(\mathcal A-\frac{\mathcal AT+T\mathcal A}2+\frac I2\right)
 +\mathcal AT\mathcal A+\frac{\mathcal AT+T\mathcal A}2-\frac I2\right].
\]
\begin{lemma}
The $f_i$ diagonalize $J$ in increasing order of its eigenvalues.
\end{lemma}
\begin{proof}
We give the ordering argument explicitly in the spirit of the oscillation theory of Gantmacher and Krein \cite{GK}. Integration by parts gives symmetry in $L^2$. Substituting $\mathcal A t^l=l(l+1)t^l-l^2t^{l-1}$ gives a symmetric tridiagonal matrix in monomials with edge $-h^4(l+1)^2(N^2-(l+1)^2)$ between $l,l+1$. Its last outgoing edge vanishes, and the two symmetries imply commutation with $H_N(1)$ in coefficient coordinates.

Every minor of the Hilbert matrix is strictly positive by the Cauchy determinant. Hence its multiplicative action on each exterior power has a simple largest eigenvalue with strictly positive eigenvector. This also gives simplicity of the original spectrum. On the same exterior power the additive action of the tridiagonal matrix has negative off-diagonal entries along a connected graph of single adjacent moves. No such move permutes the ordered factors. By Perron's theorem applied after subtraction from a large scalar matrix, the lowest eigenvector is strictly positive up to sign. Both extremal vectors are wedges from a common orthonormal eigenbasis and cannot be orthogonal. Their initial subspaces therefore coincide at every dimension.
\end{proof}
In shifted orthonormal Legendre polynomials, $\mathcal A$ has diagonal $l(l+1)$ and $T$ has diagonal $1/2$ and edges $l/(2\sqrt{4l^2-1})$ between $l-1,l$. We use the same letter $J$ for the resulting Jacobi matrix.

\section{Numbering and normalized waves}
Let $h=1/N$, $x_l=(l+1/2)h$, $0\le l<N$, and $s=(k-1/2)h$ in a fixed compact subinterval of $(0,1)$. Brackets denote normalized circle average. Write $t=(1+\cos\theta)/2$. In the shifted orthonormal Legendre basis the matrix $J$ has diagonal and edge
\[
J_{ll}=\frac{x_l^2+x_l^4}{2}+h^2(3/8+x_l^2/4)-19h^4/32,
\qquad
J_{l-1,l}=-\frac{y^2(1-y^2)}{4\sqrt{1-h^2/(4y^2)}},\quad y=lh.
\]
Indeed the diagonal is $h^4[N^2(L_l+1)+L_l^2+L_l-1]/2$ with $L_l=l(l+1)$. Thus with edges evaluated at their midpoints the symbol on interior strips is
\[
P=(1-t)x^2+tx^4,\qquad P_2=3/8+x^2/4-(1-x^2)\cos\theta/16,
\qquad J=\operatorname{Op}_h(P+h^2P_2)+O(h^4).
\]
The expansion of the edge beyond leading order is used only away from zero.

\begin{lemma}[Uniform localization along the deformation]

Put $J_u=(1-u)\operatorname{diag}(x_l^2)+uJ$ and $P_u=(1-u)x^2+uP$, $0\le u\le1$. Write $M_k(u)$ for its  $k$th increasing eigenvalue. For $0<M<1$ let $X_u(M,\theta)$ solve $P_u(X_u,\theta)=M$ in $(0,1)$ and $Q_u(M)=\langle X_u\rangle$. The levels $M_k(u)$ stay in a common compact subset of $(0,1)$. Their normalized eigenvectors have exponentially small norm outside any fixed enlargement of the interval of values of $X_u(M_k(u),\cdot)$ in the coordinate $x_l$.

\end{lemma}
\begin{proof} Along any sequence $u\to u_0$, normalized traces of fixed powers converge to the moments of $P_{u_0}$ on the unit strip with normalized product measure. In a path of fixed length each entry can be frozen at the starting coordinate with error $O(h)$, since even at the first edge replacing the square root factor by one costs $O(h^2)$ after multiplication by $y^2$. Only a bounded number of rows meet an endpoint. The frozen return sum is the constant Fourier coefficient of the power. Spectra are uniformly bounded by row sums. Polynomial approximation gives weak convergence, and strict monotonicity in $x$ gives the continuous strictly increasing distribution $Q_{u_0}$. Taking subsequences of $s$ proves the compactness assertion.

For the second assertion use half the prescribed enlargement and compress to either exterior interval. The diagonal of $J_u-M_k(u)$ exceeds the sum of absolute off-diagonal entries in modulus by a uniform positive amount. Indeed the two signed row bounds are the extrema of $P_u$ there up to $O(h)$, and the level is uniformly separated by compactness. After division by the diagonal, the off-diagonal matrix has maximum row sum $\rho<1$. Its powers of order below the distance between two indices vanish at that entry. The inverse therefore has entries bounded by $C\rho^{|l-r|}$. The forcing from the omitted block is supported at the inner boundary. The remaining half of the enlargement gives distance at least $cN$. This includes $u=0$. \end{proof}

\begin{lemma}[Absolute numbering]

Uniformly along the deformation,
\[
Q_u(M_k(u))=s+O(h^2).
\]
In particular the distances to both neighboring levels are bounded below by $ch$.

\end{lemma}
\begin{proof} Extend the vector by zero and identify it with its Fourier series in $e^{il\theta}$. For smooth symbols compactly supported in $x$ set
\[
(\operatorname{Op}_h b)_{lr}=b_{l-r}(h(l+r+1)/2).
\]
The operator norm is bounded by $\sum_p\sup_x|b_p(x)|$. In a product, modes $p,q$ contribute $b_p(x+hq/2)c_q(x-hp/2)$. The first correction is antisymmetric and obeys the product rule. The order-two remainder in norm is bounded by
\[
Ch^2\sum_{p,q}(1+|p|+|q|)^2\|b_p\|_{C^2}\|c_q\|_{C^2}.
\]
Consequently a symmetric triple product with outer symbol $g$ and middle symbol $b$ equals $\operatorname{Op}_h(g^2b)+O(h^2)$. Separated supports give $O(h^A)$ for every fixed $A$ by expanding to order $A$. These statements hold locally with nested cutoffs equal to one successively on larger strips around the range in Lemma 3.1. In particular multiplication by the diagonal $x_l$ on discarded tails costs at most one extra power of $1+|p|$ in the Fourier sums.

Fix $M=M_k(u)$, $X=X_u(M,\cdot)$ and take
\[
g^2=\int_0^1 \partial_x P_u(X+v(x-X),\theta)\,dv .
\]
On the working strip $g$ is uniformly positive and smooth. Use the triple product with $b=x-X$ and $G=\operatorname{Op}_h g$. The leading symbol is $P_u-M$. The product of $G$ with the quantization of $1/g$ is the identity up to $O(h^2)$ on the smaller strip because the first correction vanishes. Applying this left inverse to the triple product on an eigenvector $f$ yields
\[
\|(h(-i\partial_\theta+1/2)-X)Gf\|_2=O(h^2),\qquad \|Gf\|_2\asymp1 .
\]
Here the inverse is local. Lemma 3.1 and the separated support estimates apply also to $Gf$ and the first-order expression by enlarging the strip twice.

Conjugate by the periodic multiplier $\exp(i\int_0^\theta(X-Q_u(M))/h)$. The resulting diagonal has entries $h(l+1/2)-Q_u(M)$ for all integer $l$. Hence $Q_u(M_k(u))/h$ lies within $Ch$ of a half-integer. For small $h$ these neighborhoods are disjoint. Continuity in $u$ fixes the label at its value $k-1/2$ for $u=0$. On a slightly larger compact interval $Q_u'=\langle 1/\partial_xP_u(X,\theta)\rangle$ is bounded above and below by positive constants. Subtract the formulas at neighboring indices and apply the mean value theorem. \end{proof}

\begin{lemma}[Transport and parity]

Set $u=1$, $M=M(s)=Q_1^{-1}(s)$, $X=X_1(M,\theta)$, $S=\int_0^\theta X$, $V=P_x(X,\theta)$ and $a=(V\langle1/V\rangle)^{-1/2}$. There are real smooth periodic amplitudes $c,e$, odd and even respectively, such that, after choice of sign,
\[
M_k(1)=M+h^2\gamma(s)+O(h^4),\qquad
f_k=e^{iS/h-i\theta/2}(a+ihc+h^2e)+O_{L^2}(h^3).
\]
Here $f_k$ is the Fourier series of Legendre coefficients. The normalization is $\langle ac\rangle=0$, $2\langle ae\rangle=-\langle c^2\rangle$.

\end{lemma}
\begin{proof} The carrier is periodic since $s/h=k-1/2$. Its product with each smooth amplitude has negligible Fourier tail outside an enlarged range of $X$. Integration by parts $A$ times at mode $l$ bounds the coefficient there by $C_A h^A(1+|hl|)^{-A}$, using phase derivative $X-x_l$. Hence projection onto the finite matrix costs arbitrarily high powers of $h$, even with fixed Sobolev weights.

For $r=0,\pm1$ conjugation replaces the argument of the midpoint multiplier by $X+hD_r$, $D_r=-i\partial_\theta+r/2$. Expand
\[
\sum_{r=-1}^1 e^{ir\theta}\big[P_r(X+hD_r)+h^2(P_2)_r(X+hD_r)\big]-M
=-ih\mathcal L+h^2R_2+ih^3R_3+O(h^4)
\]
on smooth amplitudes. Here $P_r$ are Fourier modes of $P$, with the subscript in $(P_2)_r$ denoting modes of the second symbol. These are polynomials. To compute the coefficient at order $j$ in the $m$th power use $A_{0,0}=I$, zero outside $0\le j\le m$, and $A_{m+1,j}=XA_{m,j}+D_r A_{m,j-1}$. Thus no commutation of differentiation and $X$ is assumed. The first coefficient gives $\mathcal L=V\partial_\theta+V'/2$ with total derivative along $X$. In fact the derivatives falling on $X$ give $P_{xx}X'/2$ inside the scalar term and the midpoint shift gives $P_{x\theta}/2$.

At order $j$ a term with $m$ factors of $r$ contains $j-m$ differentiations for the principal polynomial, or $j-2-m$ for the second symbol. Pairing opposite modes converts odd powers of $r$ to imaginary odd functions and even powers to real even functions. Since $X$ is even, the order-$j$ coefficient preserves parity for even $j$ and reverses it for odd $j$, and is respectively real or purely imaginary on real functions. Thus $R_2$ preserves parity and $R_3$ reverses it.

Now $\mathcal L f=\sqrt V(\sqrt V f)'$ and $\mathcal L a=0$. A periodic solution of $\mathcal L f=g$ exists exactly when $\langle ag\rangle=0$, and its component along $a$ is free. Set
\[
\gamma=\langle a R_2a\rangle,\qquad
\mathcal L c=\gamma a-R_2a,\qquad
\mathcal L e=(R_2-\gamma)c+R_3a.
\]
The first right-hand side is even and orthogonal to $a$, hence the normalized $c$ is odd. The second is odd, so its orthogonality is automatic. Choose the even solution with the stated normalization. Integration against $1/\sqrt V$ gives smoothness with uniform derivative bounds on interior compacts. These parity choices also make all Fourier coefficients of the trial wave real.

The projected trial vector has squared norm $1+O(h^4)$ and residual $O(h^4)$ at $M+h^2\gamma$. Lemma 3.2 places the  $k$th level within $O(h^2)$ and all others at distance at least $ch$ from this trial energy for small $h$. Expansion in the orthonormal eigenbasis gives the asserted energy error and an orthogonal component of norm $O(h^3)$. \end{proof}

\section{Recovering the logarithmic spacing by dilation}\label{gap}
A polynomial derivative connects the two bases without subtracting approximations to exponentially small eigenvalues. The only possible degeneracy is a vanishing limit of the ratio of adjacent levels. To rule it out we use the same identity at every fixed separation.

\begin{proposition}\label{gaplaw}
For $i/N$ in an interior compact interval,
\[
 \log(\lambda_i(1)/\lambda_{i+1}(1))=\tau(ih)+O(h^2),
 \qquad 0<Y(ih)<U(ih).
\]
\end{proposition}
\begin{proof}
\textit{Step 1. A boundary value and a singular integral.}
Set $\mathcal D=t\partial_t$ and $D_{ij}=\av{f_i,\mathcal D f_j}$ with inner products linear in the second argument. Since dilation is diagonal in monomials,
\[
 D_{ij}=\sqrt{\lambda_i(1)/\lambda_j(1)}\,\av{v_i,\diag(l)v_j},
 \qquad D_{ji}=\frac{\lambda_j(1)}{\lambda_i(1)}\overline{D_{ij}}.
\]
In the Legendre basis the diagonal is $l$, entries below it vanish, and an entry $l<m$ is $\sqrt{(2l+1)(2m+1)}$ by integration by parts at $1$. Multiply the Legendre coefficients of $f_i$ by $\sqrt{x_l}$ and call the Fourier series $g_i$. For $i\ne j$ this gives
\begin{equation}\label{dil}
 hD_{ij}=\overline{g_i(0)}g_j(0)+
 \av{-\ii\operatorname{pv}\cot(\theta/2)\,\overline{g_i(\theta)}g_j(\theta)}_\theta .
\end{equation}
Indeed the Fourier coefficients of the distribution are $-\operatorname{sign}(l)$ by Abel summation of the sine series. The diagonal discrepancy $-hI/2$ vanishes between distinct vectors.

\textit{Step 2. Midpoint cancellation.}
For $j=i+m$ with fixed positive $m$, put $v=(i+(m-1)/2)h$. Lemma 3.3 applied on both sides of $v$ gives
\[
 hD_{i,i+m}=U(v)+Y_m(v)+O_m(h^2),\quad
 hD_{i+m,i}=U(v)-Y_m(v)+O_m(h^2),
\]
where $Y_m=\av{X p_s\sin(m\psi_s)\cot(\theta/2)}$ and $Y_1=Y$.
Here are details of the error in the singular pairing. Cut off $\sqrt{x}$ smoothly outside a slightly enlarged interior strip, using Lemma 3.1. For a smooth compactly supported multiplier $a(x)$ the Fourier integral of $a$ acts by translations $\theta\mapsto\theta+h\xi$ with factor $e^{\ii h\xi/2}$. After the carrier is removed, expand the translated phase and amplitude to order two. The remainder is bounded in $C^1$ by $Ch^3$ after integration, since each Taylor bound costs only a fixed polynomial in $|\xi|$ and the Fourier transform decreases rapidly. The coefficient at order one is purely imaginary for real leading amplitude, by the Fourier differentiation rule. Thus the leading amplitude for $g_i$ is $\sqrt{Xp_s}$. The $L^2$ error $O(h^3)$ in the wave contributes $O(h^{5/2})$ in the sum of absolute Fourier coefficients by Cauchy--Schwarz on $N$ modes and the negligible exterior tails. The other factor costs $O(h^{-1/2})$ in that sum. Bounded Fourier coefficients of both distributions in \eqref{dil} give total error $O(h^2)$.

In the remaining product the two order-one imaginary corrections cancel up to $O_m(h^2)$ because their parameters differ by $mh$. Taylor expansion about $v$ gives phase difference $m\psi_v+O_m(h^2)$ since $\partial_s S=\psi_s$. These errors hold in $C^1$ after removing the common carrier, which suffices for the principal value. Parity gives the displayed formulas.

\textit{Step 3. Strict positivity.}
Since $\psi_s$ maps $(0,\pi)$ increasingly onto itself, $Y>0$. The case $m=1$ shows that along $ih\to s$ the eigenvalue ratio tends to $(U-Y)/(U+Y)\ge0$. Suppose it vanishes at some interior $s$. Then the ratio at every fixed positive separation vanishes by ordering. Step 1 and Step 2 imply $Y_m=U$ for all $m\ge1$. Changing variables to $\psi=\psi_s(\theta)$ gives
\[
 X(\theta)\cot(\theta/2)=U\cot(\psi/2).
\]
Indeed the difference is a smooth odd function of $\psi$ because the residues agree at zero, and all its sine coefficients vanish since $\av{\cot(\psi/2)\sin(m\psi)}=1$.

Write $y=\tan(\theta/2)$, $r=\sqrt M$ and $Z=X^2$. The last identity and the graph equation imply
\[
 \tan(\psi/2)=Uy/X,\qquad Z^2+y^2Z=r^2(1+y^2),\qquad
 \psi'=\frac{2rU(1+y^2)}{X(2Z+y^2)} .
\]
The last equality uses $U=1/(4rQ_*'(M))$. At $\theta=\pi$ the tangent identity yields $\psi'=r/U$ while the density gives $2U$, hence $2U^2=r$. Differentiating the tangent identity at general $y$ gives
\[
 (2Z+y^2)(Z-yZ_y/2)=2r(Z+U^2y^2).
\]
Insert $Z=r+(r-1)y^2/2+O(y^4)$. The coefficients of $y^2$ give $r^2=r(r-1)+2rU^2$, so $2U^2=1$. This contradicts $r<1$. Compactness now permits taking logarithms with uniform error in Step 2.
\end{proof}

For later use put $\rho_r=\lambda_{k+r}(1)/\lambda_k(1)$. Summing Proposition~\ref{gaplaw} in either direction and expanding about $s=(k-1/2)h$ gives, for $|r|\le h^{-1/10}$,
\begin{equation}\label{rho}
 \rho_r^{-1}=e^{\tau r}\left(1+\tfrac h2\tau' r^2+O(h^2(1+|r|)^4)\right).
\end{equation}
The oriented sum of the half-integer offsets is $r^2/2$ for either sign of $r$.

\section{From the local weight to the indexed eigenvalue}
We first assume $b$ smooth. In the basis $v_{k+r}$, division of the weighted matrix by $\lambda_k(1)$ gives $\rho^{1/2}W\rho^{1/2}$, with $\rho=\diag(\rho_r)$ and $W_{rl}=\av{f_{k+r},w f_{k+l}}$. The potentially large diagonal makes the norm of a direct residual difficult to control. We work with the inverse equation.

\subsection{Two approximations for the same vector}
Let $F(s,\psi)=e^{B(s,\psi)}$ and denote its Fourier coefficients by $F_d$. Set $R=\lfloor h^{-1/10}\rfloor$.
\begin{lemma}\label{weight}
For $|r|,|l|\le R$,
\begin{equation}\label{weightlaw}
 W_{rl}=F_{r-l}+\tfrac h2(r+l)\partial_s F_{r-l}
       +O(h^2(1+|r|+|l|)^6).
\end{equation}
\end{lemma}
\begin{proof}
In the Fourier representation of interior Legendre waves, multiplication by $w$ can be replaced by multiplication by $w(t(\theta))$ with norm error $O(h^2)$ on each wave. To see this, extend the half-line matrix of $T$ by a zero block on negative indices and compare with the bilateral matrix $T_0$ of diagonal $1/2$ and edges $1/4$. On the working strip the difference is $O(h^2)$. For $|\xi|\le h^{-1/2}$ the exponential of $\ii\xi T_0$ moves a vector supported there beyond a fixed enlargement by less than any power of $h$, since the exponential series requires at least $c/h$ steps. Duhamel's formula then bounds the difference of the exponentials on the wave by $O(h^2|\xi|)$ plus rapidly decreasing errors from localization. Integrate against the Fourier transform of a smooth compactly supported extension of $w$. Its tail beyond $h^{-1/2}$ is negligible.

At the midpoint $s+h(r+l)/2$ the product of the two amplitudes in Lemma 3.3 is $p$ there up to $O(h^2(1+|r-l|)^2)$. The imaginary terms cancel to this accuracy. The phase difference is $(l-r)\psi$ there up to $O(h^2|l-r|^3)$. Changing variables absorbs $p$, and expanding the resulting Fourier coefficient about $s$ proves \eqref{weightlaw}.
\end{proof}

Let $\mathcal N=-\ii\partial_\psi$ and let $\mathcal T_\tau$ act diagonally by $e^{\tau r}$ on Fourier mode $r$. Set
\[
 g_0=0,\quad g_d=\frac{b_d}{e^{\tau d}-1}\quad(d\ne0),\qquad
 c=\exp g,\qquad \Lambda=e^{b_0}.
\]
The letter $c$ here denotes the solution of the local equation, independent of the transport amplitude in Lemma 3.3. We have
\begin{equation}\label{frozen}
 Fc=\Lambda\mathcal T_\tau c,\qquad |c|^2=e^{b_0-B},\qquad
 \bar c\,\mathcal T_\tau c=1 .
\end{equation}
Indeed $\mathcal T_\tau g=g+B-b_0$ and $g+\bar g=b_0-B$. Exponentiation is valid in every weighted convolution algebra with weight $(1+|r|)^a\max(1,e^{\tau r})$, $a\ge0$, by submultiplicativity and rapid decay. The norms for each fixed $a$ are bounded uniformly on interior compacts, also when $b$ is replaced by $zb$, $0\le z\le1$.

\begin{lemma}\label{res}
Let $C$ contain the Fourier coefficients of $c$ on $|r|\le R$ and zero elsewhere in the finite block. Then
\begin{align}
 \av{C,WC}&=\Lambda+h\Re\av{\mathcal N c,(\partial_s F)c}+O(h^2),\label{num}\\
 \av{C,\rho^{-1}C}&=1+\tfrac h2\tau'\av{c,\mathcal N^2\mathcal T_\tau c}+O(h^2),\label{den}\\
 \|WC-\Lambda\rho^{-1}C\|_2&=O(h).\label{resid}
\end{align}
\end{lemma}
\begin{proof}
The scalar formulas follow by summing \eqref{rho} and \eqref{weightlaw} against the rapidly decreasing coefficients, using \eqref{frozen}. For \eqref{resid} we need all rows of the matrix. By Lemma 3.3 the Fourier representation of $\sum_r C_r f_{k+r}$ is
\[
 e^{\ii S_s/h-\ii\theta/2}\sqrt{p_s}\,c(\psi_s)+O_{L^2}(h).
\]
Indeed the error for each summand before weighting is $O(h(1+|r|)^2)$. The replacement in Lemma~\ref{weight} applies to the sum by absolute summability. Multiplication by $w$ changes its profile to $Fc$. Synthesis with coefficients $\Lambda\rho_r^{-1} C_r$ instead produces $\Lambda\mathcal T_\tau c$ with error $O(h)$ by \eqref{rho}. These profiles agree. Orthogonal projection onto all polynomials of degree below $N$ and expansion in the $f_i$ cannot enlarge the error.
\end{proof}

\subsection{Why the index is preserved}
\begin{lemma}\label{select}
Uniformly on interior compacts the inverse level with index $k$ in increasing order is the unique one near $\Lambda^{-1}$, with a fixed separation from the others. Moreover
\begin{equation}\label{quot}
 R_{N,k}(w)=\log\frac{\av{C,WC}}{\av{C,\rho^{-1}C}}+O(h^2).
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal I=W^{-1/2}\rho^{-1}W^{-1/2}$ and $y=W^{1/2}C$. The eigenvalues of $\mathcal I$ are reciprocals of the normalized weighted levels, since reversing the two invertible factors of a product preserves the spectrum. By positivity of $w$ and Lemma~\ref{res}, $\|y\|$ is bounded below and $\|(\mathcal I-\Lambda^{-1})y\|=O(h)$. Thus some logarithmic eigenvalue of the original weighted matrix is within $O(h)$ of
\[
 m_i(z)=\log\lambda_i(1)+z b_0((i-1/2)h)
\]
when the construction is centered at $i$ and the weight is $e^{zb}$. This is uniform in $0\le z\le1$.

Fix the desired compact interval and enlarge it slightly within $(0,1)$. By Proposition~\ref{gaplaw} consecutive centers are separated by at least $g_*>0$ throughout this larger interval for large $N$. Divide $[0,1]$ into a fixed number $P_0$ of steps with $2\|b\|_\infty/P_0<g_*/4$. At zero the labels agree exactly. At each step both the actual log levels and the centers move by at most $\|b\|_\infty/P_0$ by min--max and the averaging formula. If the labels agree to $O(h)$ before the step, at its end the two neighbors of index $i$ still lie on opposite sides of $m_i$ at distance at least $g_*/2$. By ordering only index $i$ can supply the level within $O(h)$ already proved to exist. Discard one index at either end at each step. The fixed enlargement absorbs all these losses, including the two neighbors at the final step. Exponentiating in normalized coordinates gives the asserted inverse gap.

For unit $y/\|y\|$ the spectral weights outside the selected level have total mass $O(h^2)$. Their first absolute moment about $\Lambda^{-1}$ is also $O(h^2)$ since there the absolute distance is bounded by its square divided by the gap. Thus the inverse Rayleigh quotient differs from the selected inverse level by $O(h^2)$ independently of the largest inverse eigenvalue. Taking its negative logarithm proves \eqref{quot}.
\end{proof}
\subsection{Evaluation of the correction}
\begin{proof}[Proof of Theorem~\ref{strong}]
By \eqref{num}, \eqref{den} and \eqref{quot}, the coefficient of $h$ is
\[
 \Lambda^{-1}\Re\av{\mathcal N c,(\partial_s F)c}
 -\frac{\tau'}2\av{c,\mathcal N^2\mathcal T_\tau c}.
\]
Since $\mathcal N c=c\mathcal N g$ and $F|c|^2=\Lambda$, the first term is
$\av{(\partial_s B)\Re(\mathcal N g)}=\sum_{d>0}d\coth(d\tau/2)b_db'_d$.
For $g^+=\mathcal T_\tau g$ the second inner product is
\[
 \av{\mathcal N^2g^++(\mathcal N g^+)^2}
 =2\sum_{d>0}\frac{d^2e^{d\tau}}{(e^{d\tau}-1)^2}b_d^2 .
\]
Here the first average vanishes by periodicity and $g_d^+g_{-d}^+=-e^{d\tau}b_d^2/(e^{d\tau}-1)^2$. Combining the two expressions gives exactly half the derivative in \eqref{energy}. Smoothness and compactness allow termwise differentiation.
\end{proof}

\begin{corollary}\label{cancel}
For smooth $b$, $C_s(b)\to0$ as $s\uparrow1$.
\end{corollary}
\begin{proof}
Use dots for derivatives in $q=1-s$ at zero and $\psi$ for the endpoint angle. At that endpoint
\[
 X=1,\quad p=\frac{\sqrt2}{1+t},\quad
 \tan(\psi/2)=\tan(\theta/2)/\sqrt2,\quad
 t=\frac{1+\cos\psi}{3-\cos\psi}.
\]
At fixed $\theta$, $\dot X=-p$. Differentiating $p$ gives $\dot p/p$ equal to $\sqrt2(1+5t)/(2(1+t)^2)$ minus its mean in $\psi$. This is $\sqrt2(\cos\psi-\cos(2\psi)/2)/4$. Integration gives $\dot\psi=\sqrt2(\sin\psi-\sin(2\psi)/4)/4$.

To expand the spacing, change variables in $Y$ to $\psi$. At zero $U=Y=1/\sqrt2$. Differentiating $U$ gives $\dot U/U=-3\sqrt2/8$. In $Y$ we hold $\psi$ fixed, so $\dot\theta=-\dot\psi/p$. Differentiating $X\cot(\theta/2)$ under this change gives
\[
 \dot Y/U=\av{-p(1+\cos\psi)+\dot\psi\cot(\psi/2)}_\psi=-7\sqrt2/16 .
\]
It follows that $e^{-\tau}=(U-Y)/(U+Y)=q/(16\sqrt2)+O(q^2)$, with a smooth remainder since the apparent pole cancels against the sine.

At fixed $\psi$, $\dot B=-\dot\psi\partial_\psi B$. For a variation $\sin(l\psi)\partial_\psi B$ the derivative of $\sum_{d>0}d b_d^2$ is
\[
 \sum_{d>0}d b_d[(d-l)b_{d-l}-(d+l)b_{d+l}].
\]
Shifting indices leaves zero for $l=1$ and $-b_1^2$ for $l=2$. Thus the classical part of $\E$ contributes $-\sqrt2 b_1^2/16$, whereas the remaining part contributes $2b_1^2/(16\sqrt2)$. Smoothness up to $q=0$ of the graph and the angle gives uniform rapid decay of the Fourier coefficients and their derivatives. The two contributions cancel.
\end{proof}
The corollary concerns the coefficient only. It gives no extension of the remainder in \eqref{law} to the endpoint.

\section{The smallest levels}\label{bottom}
At the lower endpoint the graph reaches the last Legendre coordinate. We switch to inverse moment matrices. A short arc around $-1$ carries the relevant singular values. To retain relative accuracy we need both an almost isometric comparison on this arc and a lower bound against which to measure the discarded tails.

\subsection{A common finite factor}
For the moment take $w$ to be a real polynomial positive on $[0,1]$ with simple roots, none at $-1$, or the constant one. Write $P_l^w$ for its monic orthogonal polynomials and $p_l^w$ for their orthonormal versions with positive leading coefficients. Define
\[
 K_N^w=\sum_{l<N}|p_l^w(-1)|^2 .
\]
\begin{lemma}\label{transfer}
For any integers $1\le m=o(N)$, uniformly for $0\le j<m$,
\[
 \frac{K_N^w\lambda_{N-j}(w)}{K_N^1\lambda_{N-j}(1)}=1+o(1).
\]
\end{lemma}
\begin{proof}
\textit{Step 1. Localization.}
Let $J_N^w$ denote the compression of multiplication by $t$ in the orthonormal polynomial basis in reverse degree order. In the original order its edges $a_l$ between $l-1,l$ and diagonal $\beta_l$ satisfy
\[
 a_l=1/4+O(l^{-2}),\qquad \beta_l=1/2+O(l^{-2}).
\]
This follows from \cite[Theorem 1.10, (1.25)--(1.26)]{KM} for a positive analytic factor with both endpoint exponents zero, taking the square root for the off-diagonal recurrence and rescaling to $[0,1]$.

For $z=-e^{\ii\theta}$ let $v_w(z)=(zI-J_N^w)^{-1}e_0$ near $-1$. The vector of polynomials in reverse order is $a_N p_N^w(z)v_w(z)$ by the recurrence. If $A_w$ is their coefficient matrix then $A_wH_N(w)A_w^*=I$. Parseval identifies the eigenvalues of $H_N(w)^{-1}$ with those of the circle integral of the polynomial vector times its adjoint, since $A_w^*A_w$ and $A_w A_w^*$ have identical eigenvalues. Dividing the integral by $K_N^w$, its part on $|\theta|\le r$ is the product of a factor and its adjoint, with factor
\[
 f\longmapsto\int_{-r}^r W_w(\theta)^{1/2}
 \frac{v_w(z)}{\|v_w(-1)\|} f(\theta)\frac{\dd\theta}{2\pi},\qquad
 W_w=|p_N^w(z)/p_N^w(-1)|^2.
\]
A scalar phase has been removed. The omitted positive operator has norm at most $Ce^{-cNr^2}$ for small $r$. Indeed for $l\ge N/2$ the squared polynomial ratio is the product over its zeros $t_a$ of $1-2t_a(1-\cos\theta)/(1+t_a)^2$, bounded by $e^{-cN\theta^2}$ since the sum of the zeros is $l/2+O(1)$ by the trace. For lower degrees use $|p_{l-1}^w(-1)/p_l^w(-1)|\le a_l\le1/2$ by the resolvent formula and $\|T-I/2\|\le1/2$. Summing the trace proves the bound.

\textit{Step 2. Comparison on the arc.}
We have $|\log(W_w/W_1)|\le Cr^2$. In fact $\log W_w$ is the trace of $f_\theta(J_N^w)$ for $f_\theta(t)=\log(1-2t(1-\cos\theta)/(1+t)^2)$. Its derivative in $t$ is $O(r^2)$. The two Jacobi matrices differ by bounded trace norm by summability of coefficient differences. Integrate the derivative of the trace on their line segment, using cyclicity first for polynomials and then uniform approximation of $f_\theta'$.

Choose $|\xi|<1$ by $z=1/2+(\xi+\xi^{-1})/4$, so $\xi(-1)=-3+2\sqrt2$. Put $A_N=2J_N^w-I$. The generating function of the second kind Chebyshev polynomials gives
\[
 v_w(z)=4\xi\sum_{l\ge0}\xi^l W_l,\qquad W_l=U_l(A_N)e_0 .
\]
Since $\|W_l\|\le l+1$ and $|\xi|$ stays below a fixed number less than one, truncation after $P$ costs $O(e^{-cP})$. For $P=o(N)$ the column matrix $\mathcal W=[W_0,\ldots,W_P]$ differs from the standard inclusion by $O(P^2/N^2)$ in operator norm. Indeed, with $A_0$ the free half-line matrix with edges $1/2$ and zero diagonal, the recurrence gives
\[
 W_l-e_l=2\sum_{i=0}^{l-1} U_i(A_0)(A_N-A_0)W_{l-1-i}
\]
after extending $A_N$ by zero. For fixed $i$ the input column matrix is a shift of $\mathcal W$ of norm at most $\|\mathcal W\|$. Only the first $P$ coordinates are used there, so the difference of the matrices costs $O(N^{-2})$. Summing $i+1$ gives $O(P^2/N^2)\|\mathcal W\|$ and absorption proves the claim.

Let $B_*$ be the arc factor with vector $4\xi(1,\xi,\ldots,\xi^P)^t$ normalized by its norm at $-1$, and weight $W_1$. The factor for either weight is obtained by right multiplication by $\sqrt{W_w/W_1}$, left multiplication by $\mathcal W$, and scalar rescaling by $1+O(P^2/N^2+e^{-cP})$, up to operator error $O(e^{-cP})$. This follows by applying the same series at $-1$, where the resolvent vector has norm at least $1/2$. Min--max bounds the relative distortion before the additive error by $O(r^2+P^2/N^2+e^{-cP})$.

\textit{Step 3. Relative size of the tails.}
Take $x=m/N$, $r=x^{1/4}$, $P=\lceil\sqrt{mN}\rceil$ and $\eta=\sqrt{x}$. On $[-\eta,\eta]$, $W_1\ge e^{-Cm}$ by the same product, $|\xi|\ge c$ and $|\xi(\theta)-\xi(\phi)|\ge c|\theta-\phi|$ by projection onto the tangent at zero. For a polynomial $A$ of degree below $m$ with unit coefficient norm,
\[
 \|A(\xi(\cdot))\|_{L^2[-\eta,\eta]}\ge
 \sqrt{\eta/m}\,(c\eta)^{m-1}.
\]
To see this, choose a point in the middle half of each of $m$ equal cells where the value is bounded by the norm times $\sqrt{m/\eta}$. In Lagrange interpolation the coefficient norm of each numerator is at most $2^{m-1}$ and the denominator for cell $i$ is at least $(c\eta/m)^{m-1}i!(m-1-i)!$, $0\le i<m$. Sum the reciprocals using $2^{m-1}/(m-1)!$ and use the factorial lower bound. The constant case follows directly.

Apply this inequality to $B_*^*$ on the first $m$ coordinates. Its $m$th squared singular value is at least $\exp[-Cm\log(eN/m)]$. Since $m\log(eN/m)=o(\sqrt{mN})$, the truncation error in singular values and the off-arc error in squared singular values are negligible relative to this bound. Both normalized inverse spectra therefore agree to relative $o(1)$ up to index $m$. Taking reciprocals proves the lemma.
\end{proof}

\subsection{Identifying the endpoint measure}
\begin{proof}[Proof of Theorem~\ref{leading}]
In the interior, Theorem~\ref{strong} and uniform approximation of $b$ by smooth functions suffice. In fact both $R_{N,k}$ and the claimed mean are Lipschitz with constant one in the uniform norm of $b$ by min--max and positivity.

For $j=o(N)$, start with the weights in Lemma~\ref{transfer}. Suppress the superscript for Lebesgue monic polynomials. Write $\Phi(z)=2z-1+2\sqrt{z(z-1)}\sim4z$ at infinity. Then $P_{l+1}(z)/P_l(z)\to\Phi(z)/4$ off the interval. Indeed $P_l/P_{l+1}$ is the first diagonal resolvent entry of the reversed block of size $l+1$. Its moments converge by finite paths to those of the constant half-line matrix with diagonal $1/2$ and edges $1/4$. Polynomial approximation applies to the resolvent function and the limiting entry solves $m=1/(z-1/2-m/16)$ with $m\sim1/z$, giving $4/\Phi$.

Let $w$ have degree $D$, leading coefficient $c_*$ and roots $\zeta$. Expand $wP_l^w$ in $P_l,\ldots,P_{l+D}$ by orthogonality. The polynomial whose coefficients are these expansion coefficients in ascending order tends coefficientwise to
$c_*\prod_\zeta(y-\Phi(\zeta)/4)$ by evaluation at the roots, division by $P_l(\zeta)$ and invertibility of the limiting Vandermonde system. The constant coefficient is the ratio of squared monic norms, by pairing with $P_l$. Its limit is $|c_*|\prod_\zeta|\Phi(\zeta)/4|$. Writing $v=1/\Phi(-1)$ and $u_\zeta=1/\Phi(\zeta)$, the identity
\[
 4(z-\zeta)=(\Phi(z)-\Phi(\zeta))(1-1/(\Phi(z)\Phi(\zeta)))
\]
gives the limiting modulus of $P_l^w(-1)/P_l(-1)$ as $\prod_\zeta|1-vu_\zeta|^{-1}$. Summing squares after normalization preserves the ratio limit since $K_N^1\to\infty$. Hence
\[
 K_N^1/K_N^w\longrightarrow |c_*|\prod_\zeta\left(|\Phi(\zeta)/4|\,|1-vu_\zeta|^2\right).
\]
At $s=1$ we have $X=1$ and $V=2(1+t)$, so the endpoint density in the original angle equals the Poisson kernel $(1-v^2)/|1-ve^{\ii\theta}|^2$. Factoring
$t-\zeta=-(\Phi(\zeta)/4)(1-u_\zeta e^{\ii\theta})(1-u_\zeta e^{-\ii\theta})$
shows by the Poisson formula that the last limit is $\exp\int\log w\dd\mu_0$. Apply Lemma~\ref{transfer} with $m=j+1$. Positive polynomials with simple roots avoiding $-1$ approximate any positive continuous weight uniformly in logarithm by polynomial approximation and a small constant perturbation. The Lipschitz bound gives the endpoint limit for all such weights. Finally any sequence with $k\ge\delta N$ has a subsequence with $s$ tending to an interior point or to one. Continuity of the mean and the two limits prove uniformity.
\end{proof}

\section{Limits of the result and numerical checks}
\subsection{Why continuity alone gives no rate}
\begin{proposition}
For every positive sequence $r_N\to0$ there is a positive continuous weight for which the error in Theorem~\ref{leading} at $s=1/2$ along odd $N$ is not $O_w(r_N)$.
\end{proposition}
\begin{proof}
Otherwise the closed ball $\|w-1\|_\infty\le1/2$ is covered by the closed sets on which the absolute error is at most $m r_N$ for every odd $N$, with $m$ a positive integer. Baire's theorem gives such a bound on an open subball centered at $w_0$. Fix small $\eps>0$ and take $w_\pm=w_0\pm\eps\sin(2N\theta)$ in this subball, where $\theta=\arccos(2t-1)$. The perturbation has zero moments through degree $2N-2$ by the product formula for $\sin\theta\sin(2N\theta)$. The three matrices agree. The second difference of the predicted means is
\[
 \int\log(1-\eps^2\sin^2(2N\theta)/w_0^2)\dd\mu_{1/2}
 \le-\eps^2\int\frac{\sin^2(2N\theta)}{w_0^2}\dd\mu_{1/2}.
\]
The right side tends to a strictly negative number by Fourier decay, contradicting the absolute bound $4m r_N$.
\end{proof}

\subsection{Three tests at matched indices}
The calculations use direct symmetric eigensolution of the moment matrices at $2N+40$ or more decimal digits of working precision. The action of the weight is evaluated independently by quadrature. Tables report rounded diagnostics without interval error bounds. The first table compares the observed logarithmic shift and the leading mean at $N=70$, including the smallest level.
\begin{center}
\small\begin{tabular}{r rr rr rr}\toprule
&\multicolumn{2}{c}{$1+t$}&\multicolumn{2}{c}{$1+3t^2$}&\multicolumn{2}{c}{$(1+t)^2$}\\
$j$ & observed & mean & observed & mean & observed & mean\\\midrule
0&.317109&.317111&.495463&.495459&.634218&.634222\\
8&.324388&.324395&.508638&.508644&.648768&.648789\\
24&.343414&.343440&.544762&.544824&.686791&.686880\\
35&.361627&.361685&.581424&.581585&.723174&.723370\\\bottomrule
\end{tabular}
\end{center}
At $s=1/2$ the three correction coefficients in the same order are approximately $-0.002700713$, $-0.011476186$ and $-0.010802851$. For $w=1+t$, let $\eps_N=R_{N,(N+1)/2}-b_0(1/2)$ and $C=C_{1/2}(b)$. The next column after $N\eps_N$ is useful because the residual has a relatively large coefficient at these sizes.
\begin{center}
\begin{tabular}{r r r r}\toprule
$N$ & $10^5\eps_N$ & $N\eps_N$ & $N^2(\eps_N-C/N)$\\\midrule
41&$-11.6962$&$-.004795$&$-.08588$\\
71&$-5.4756$&$-.003888$&$-.08427$\\
81&$-4.6147$&$-.003738$&$-.08402$\\
101&$-3.4941$&$-.003529$&$-.08366$\\
121&$-2.8018$&$-.003390$&$-.08343$\\
141&$-2.3342$&$-.003291$&$-.08326$\\\bottomrule
\end{tabular}
\end{center}
Equation~\eqref{law} predicts boundedness of the last column. Convergence to a second coefficient would require an additional argument.

The last test concerns Proposition~\ref{gaplaw} at $N=200$. The scaled error is larger nearer the top in this sample. The theorem makes no assertion for $k/N\to0$.
\begin{center}
\begin{tabular}{r r r}\toprule
$i/N$ & $\tau(i/N)$ & $N^2[\log(\lambda_i(1)/\lambda_{i+1}(1))-\tau(i/N)]$\\\midrule
$1/4$&2.52686795&$-5.6995$\\
$1/2$&3.31881612&$-1.4769$\\
$3/4$&4.28663851&$-0.6799$\\\bottomrule
\end{tabular}
\end{center}
For this check we used the elliptic expression of \cite{Hilbert} and compared it with \eqref{tau} by independent angular quadrature. The proof of Proposition~\ref{gaplaw} does not assume the elliptic expression.

\paragraph{Use of AI.}
ChatGPT was used in developing the arguments, drafting the manuscript and preparing numerical tests. Claude reviewed the gap argument in Proposition~1, the index selection in Lemma~5.3 and Corollary~1 of draft 10. It independently recomputed selected values of $\tau$, $C_s$ and $\gamma(s)$ and checked numerical tables. It read the endpoint comparison in Lemma~6.1 without rechecking the constants in Step~3. These checks are neither formal verification nor peer review.

\end{document}